\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\R}{R_{\omega}}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Uniform average distortion of Banach space snowflakes}}
\title{Uniform average distortion of Banach space snowflakes}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
Every snowflake of a separable Banach space embeds into the original
space with $p$-average distortion at most $3$, uniformly over
$1\le p<\infty$ and $0<\omega<1$. This answers Question~38 of
Naor~\cite{Naor} affirmatively. We apply an odd radial power
map to the oriented sides of a triangle. The three pairwise sums of the
resulting vectors recover each vector and give an estimate that survives
averaging over the three vertices.
\end{abstract}

\section{The result}

For a normed space $X$ and $0<\omega<1$, write
$d_\omega(x,y)=\norm{x-y}^{\omega}$ for the snowflake metric.
Naor~\cite[Proposition~37 and Question~38]{Naor} obtained a bound
on the $p$-average distortion of $(X,d_\omega)$ into $X$ depending on
$p$ and $\omega$, and asked whether an absolute bound holds.

\begin{theorem}\label{thm:main}
Let $X$ be a separable real Banach space, let $\mu$ be a Borel probability
measure on $X$, and let $1\le p<\infty$ and $0<\omega<1$. There is a
map $f\colon X\to X$ such that for all $x,y\in X$,
\[
  \norm{f(x)-f(y)}\le 3\, d_\omega(x,y),
\]
and
\[
  \iint_{X\times X}\norm{f(x)-f(y)}^p\,d\mu(x)\,d\mu(y)
  \ \ge\
  \iint_{X\times X} d_\omega(x,y)^p\,d\mu(x)\,d\mu(y).
\]
Both integrals are understood in $[0,\infty]$.
\end{theorem}

The proof uses only real scalar multiplication, so it also applies to
complex Banach spaces regarded as real spaces.

\section{A triangle estimate}

Define the radial map $\R\colon X\to X$ by
\[
  \R(u)=
  \begin{cases}
    \norm{u}^{\omega-1}u &\text{if }u\ne 0,\\
    0 &\text{if }u=0,
  \end{cases}
  \qquad F_z(x)=\R(x-z).
\]
In particular $\norm{F_z(x)}=\norm{x-z}^{\omega}$.

\begin{lemma}\label{lem:triangle}
For all $x,y,z\in X$,
\[
  \norm{F_z(x)-F_z(y)}\le 2\,d_\omega(x,y).
\]
Moreover,
\[
  2\,d_\omega(x,y)
  \le \norm{F_x(y)-F_x(z)}+\norm{F_y(z)-F_y(x)}+\norm{F_z(x)-F_z(y)}.
\]
\end{lemma}

\begin{proof}
Put $a=\norm{x-z}$, $b=\norm{y-z}$ and $d=\norm{x-y}$, interchanging
$x$ and $y$ if necessary so that $a\ge b$. If $b=0$ the image distance
is $d^\omega$, and if $d=0$ both distances vanish. Assume $b,d>0$ and
write $A=a^{\omega-1}$ and $B=b^{\omega-1}$, so $B\ge A>0$.

When $d\ge a$, the triangle inequality gives the upper bound
$a^\omega+b^\omega\le 2d^\omega$. When $d<a$, write
\[
  F_z(x)-F_z(y)=A(x-y)-(B-A)(y-z).
\]
Since $(B-A)b=b^\omega-Ab\le a^\omega-Ab=A(a-b)$ and $a-b\le d$,
\[
  \norm{F_z(x)-F_z(y)}
  \le Ad+(B-A)b\le 2Ad\le 2d^\omega.
\]
This proves the first assertion.

For arbitrary $x,y,z$, set $P=\R(x-y)$, $Q=\R(y-z)$ and $T=\R(z-x)$.
Since $\R$ is odd,
\begin{align*}
  F_x(z)-F_x(y)&=T+P,\\
  F_y(x)-F_y(z)&=P+Q,\\
  F_z(y)-F_z(x)&=Q+T.
\end{align*}
The desired inequality follows by taking norms in
$2P=(T+P)+(P+Q)-(Q+T)$ and using $\norm{P}=d_\omega(x,y)$.
\end{proof}

\section{Choosing the centre}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Put $q=p\omega>0$ and $H_z(x,y)=\norm{F_z(x)-F_z(y)}^p$. Write
\[
  I=\iint\norm{x-y}^q\,d\mu(x)\,d\mu(y),
  \qquad
  J(z)=\iint H_z(x,y)\,d\mu(x)\,d\mu(y).
\]
The radial map is continuous away from zero and continuous at zero by
$\norm{\R(u)}=\norm{u}^\omega$. Thus $(x,y,z)\mapsto H_z(x,y)$ is
continuous. Separability ensures that the Borel $\sigma$-algebra on each
finite product is the product Borel $\sigma$-algebra, since the product
has a countable base of open rectangles. In particular Tonelli's theorem
applies and $J$ is measurable.

First suppose $I<\infty$. Divide the second inequality of
Lemma~\ref{lem:triangle} by $3$ and apply convexity of $t\mapsto t^p$
on $[0,\infty)$ to obtain
\[
 \left(\frac23\right)^p\norm{x-y}^q
 \le \frac{H_x(y,z)+H_y(z,x)+H_z(x,y)}{3}.
\]
Integrating against $\mu^{\otimes 3}$ and using cyclic symmetry yields
$(2/3)^p I\le \int J(z)\,d\mu(z)$. Hence some $z$ satisfies $J(z)\ge (2/3)^p I$. Indeed, otherwise
$(2/3)^p I-J$ would be everywhere positive and have positive integral.
For this $z$, set $f=\tfrac32 F_z$. Its $p$-th power pair integral is
$(3/2)^p J(z)\ge I$, and its required global bound follows from the
first inequality of Lemma~\ref{lem:triangle}.

Finally suppose $I=\infty$ and fix any $z\in X$. The inequality
\[
  \norm{x-y}^q\le 2^q\big(\norm{x-z}^q+\norm{y-z}^q\big)
\]
implies $\int\norm{F_z(x)}^p\,d\mu(x)=\int\norm{x-z}^q\,d\mu(x)=\infty$.
For every fixed $y$ we have
\[
  \norm{F_z(x)}^p\le 2^p\big(H_z(x,y)+\norm{F_z(y)}^p\big).
\]
The second term in parentheses is finite and constant in $x$, so
$\int H_z(x,y)\,d\mu(x)=\infty$. Thus $J(z)=\infty$ and $f=\tfrac32 F_z$
again satisfies both conclusions.
\end{proof}

\end{document}